\documentclass[11pt,letterpaper,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title{Arithmetic progressions with prescribed $\ell^p$ gaps}

\author{Vjekoslav Kova\v{c}}

\address{University of Zagreb Faculty of Science, Department of Mathematics, Bijeni\v{c}ka cesta 30, 10000 Zagreb, Croatia}
\email{vjekovac@math.hr}

\date{December 23, 2026}

\newcommand{\doiTitle}[2]{\href{https://doi.org/#1}{\emph{#2}}}
\newcommand{\arxivRef}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexRef}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\begin{document}

\begin{abstract}
For every $n\ge3$, $p\in[1,\infty)\setminus\{1,2,\ldots,n-1\}$, and $d\ge2$ we prove that every measurable subset of $\mathbb{R}^d$ of positive upper Banach density contains an $n$-term arithmetic progression with every sufficiently large prescribed $\ell^p$ gap.
\end{abstract}

\maketitle

\section{The theorem and the role of homogeneity}
For a measurable set $A\subset\mathbb R^d$ put
\[
 \overline\delta(A)=\limsup_{R\to\infty}\sup_{z\in\mathbb R^d}
 \frac{|A\cap(z+[0,R]^d)|}{R^d}.
\]
\begin{theorem}\label{main}
Let $n\ge3$ and $d\ge2$ be integers, and let $p\in[1,\infty)\setminus\{1,2,\ldots,n-1\}$.
If $\overline\delta(A)>0$, then for every sufficiently large
$\lambda$ there exist $x,y\in\mathbb R^d$ such that
\[
 x,x+y,\ldots,x+(n-1)y\in A,\qquad \|y\|_{\ell^p}=\lambda .
\]
\end{theorem}
The dimensional threshold $d\ge2$ is optimal. In $\mathbb R$ the set
$\bigcup_{k\in\mathbb Z}[k,k+1/4]$ misses every half-integer gap.

For $n=3$, Cook, Magyar, and Pramanik
\cite[Theorem~2.1]{CookMagyarPramanik2017} proved the result for
$d\ge d_p$ and asked in Remark~(c) following that theorem whether
$d\ge2$ suffices. For $n\ge4$, Durcik and Kova\v c
\cite[Problem~4]{DurcikKovac2020} asked whether there is any
threshold $D(n,p)$ above which every sufficiently large gap occurs.
The question already appears implicitly in
\cite[Section~4]{DurcikKovacRimanic2018}. In high dimensions,
\cite[Theorem~2]{DurcikKovac2020} gives an interval of gaps in
every measurable subset of $[0,1]^d$ of measure at least $\delta>0$,
with length bounded below in terms of $n,p,d,\delta$ alone.
Theorem~\ref{main} answers both questions for all $d\ge2$.

\smallskip
\noindent\emph{Related density theorems.}
Sz\'ekely \cite{Szekely} asked whether a planar set of positive
upper density realizes every sufficiently large Euclidean distance.
See also Erd\H os \cite{Erdos} and the survey \cite{Survey}.
Furstenberg, Katznelson, and Weiss \cite{FurstenbergKatznelsonWeiss1990},
Falconer and Marstrand \cite{FalconerMarstrand1986}, and Bourgain
\cite{Bourgain1986} gave affirmative answers. Kolountzakis \cite{Kol}
treated norms whose unit balls are not polytopes. Predojevi\'c
\cite{Pred} proved a two-set version in the plane under a joint
density hypothesis.

Bourgain \cite{Bourgain1986} also treated nondegenerate simplices of
dimension less than $d$ and gave a counterexample for three equally
spaced collinear points in the Euclidean metric. Graham
\cite[Section~4]{Graham} extended the obstruction to every nonspherical
configuration. For the distinct question of finite colorings at a
fixed scale see \cite{Ramsey}. Ziegler \cite{Ziegler1,Ziegler}
showed that if $A\subset\mathbb R^d$ has positive upper density and
$d\ge2$, then every $\epsilon$-neighborhood of $A$, $\epsilon>0$,
contains congruent copies of all sufficiently large dilates of any
fixed finite configuration in $\mathbb R^d$.

Lyall and Magyar \cite{LMProduct,LM} obtained exact copies of products
of simplices in sufficiently large dimension. For noncollinear
triangles in the plane see \cite[Conjecture~1]{Castro} and the recent
preprint \cite{Triangle}. Related results concern hypercube graphs
in the plane \cite{KP}, corners and extended boxes with prescribed
lengths \cite{DurcikKovac2021,DurcikKovacRimanic2018}, and anisotropic
dilates of simplices, boxes, and trees \cite{Aniso}. Magyar \cite{Magyar}
considers simplices together with their barycenters for metrics
defined by suitable even-degree forms in high dimension. A segment
together with its midpoint is a three-term progression.

Falconer, Kova\v c, and Yavicoli \cite[Question~1.6]{FKY} asked how large the
density must be to force all large dilates of \emph{every} $n$-point
configuration. Kova\v c and Santos Sep\v ci\'c \cite{KS} give nearly
matching bounds in the Euclidean case and study obstructions in other
$\ell^p$ metrics. The collinear patterns in their Theorem~2 need
not be equally spaced.

\smallskip
\noindent\emph{Two estimates on a planar arc.}
Write $Q=[0,1)^2$, and let $\mu$ be the image of a smooth probability
density $\chi$ supported in the interior of a compact interval $I$
under $\gamma(t)=(t,g(t))$. We assume $g$ real analytic near $I$
and $g''$ nowhere zero there. Write $\beta$ for uniform measure on $Q$.
For bounded measurable $\mathbf f=(f_0,\ldots,f_{n-1})$ of compact
support and a probability $\sigma$ on the plane put
\[
 T_{\lambda,\sigma}(\mathbf f)=
 \int_{\mathbb R^2}\int_{\mathbb R^2}
       \prod_{j=0}^{n-1}f_j(x+j\lambda y)\,dx\,d\sigma(y).
\]
Write $\mathbf 1_B$ for the tuple with every entry equal to $1_B$.
Our proof has two parts. The first is independent of the particular
norm. We use $U^s$ for the Euclidean Gowers norm defined below.

\begin{theorem}[Uniformity on an arc]\label{arc}
There is an integer $s=s(n)\ge2$ such that for functions bounded by
one and supported in a fixed square,
\[
 T_{1,\mu}(\mathbf f)=o(1)
 \quad\text{as}\quad \min_j\|f_j\|_{U^s(\mathbb R^2)}\to0 .
\]
\end{theorem}

\begin{proposition}[Comparison of dilates]\label{compare}
Suppose no nonzero homogeneous polynomial of degree $1,\ldots,n-1$
is constant on the arc. For functions bounded by one and supported
in $Q$, and any $\eta>0$, the number of radii satisfying
\[
 |T_{\lambda,\mu}(\mathbf f)-T_{\lambda,\beta}(\mathbf f)|>\eta
\]
in any list $1\ge\lambda_1>\cdots>\lambda_N>0$ with
$\lambda_i\ge2\lambda_{i+1}$ is bounded in terms of $n,\mu,\eta$.
\end{proposition}

The reduction to a finite list of separated radii follows the strategy
of Cook, Magyar, and Pramanik \cite[Theorem~2.2]{CookMagyarPramanik2017}.
For extremal densities when several widely separated distances or
simplex scales are forbidden, see Bukh \cite{Bukh} and Castro-Silva
\cite{Castro}. Our lower bound for the comparison measure uses the
Varnavides averaging argument \cite{Varnavides} applied to
Szemer\'edi's theorem \cite{Szemeredi}. Both discrete statements have
been formalized in Lean \cite{DHJ}.

\begin{proof}[Deduction of Theorem~\ref{main}]
Take $g(t)=(1-t^p)^{1/p}$ on a compact subinterval of $(0,1)$
with nonempty interior. The curvature is nonzero. If a form $P$
of degree $1\le m<n$ equals $c$ on the arc, then by homogeneity
and analytic continuation
\[
 P(1,z)=c(1+z^p)^{m/p}\qquad(z>0).
\]
For nonintegral $p$ the first nonconstant power at zero rules out
$c\ne0$. For integral $p$ we have $0<m/p<1$ and the binomial
series does not terminate. Thus $c=0$, whence $P=0$.

For measurable $B\subset Q$ of measure at least $\delta>0$ there is
$c=c(n,\delta)>0$ with
$T_{\lambda,\beta}(\mathbf 1_B)\ge c$ whenever $0<\lambda<c$.
Indeed tile by squares of side $\lambda$ contained in $Q$.
Those with relative density at least $\delta/4$ have total area
at least $\delta/4$ for small $\lambda$. Each contributes at least
a constant times its area by the continuous form of Szemer\'edi's
theorem \cite[Proposition~1]{DurcikKovac2020}, after rescaling.

Fix $0<\delta<\overline\delta(A)$. If missing radii were unbounded,
choose more of them, separated by factors of two, than allowed by
Proposition~\ref{compare} with $\eta=c/2$. Take a cube of relative
density above $\delta$ with side $R$ larger than the largest chosen
radius divided by $c$. By Fubini a two-dimensional coordinate slice
has relative density at least $\delta$. Rescale it to $Q$ and
divide all chosen radii by $R$. At least one exact count is positive,
a contradiction.
\end{proof}

The degree cutoff in Proposition~\ref{compare} has a simple origin.
If $P$ is homogeneous of degree $m<n$, then
\[
  \sum_{j=0}^m(-1)^{m-j}\binom mj P(X+jY)=m!\,P(Y).
\]
Thus polynomial phases at the vertices can detect $P(Y)$ alone.
Lemma~\ref{one} uses the converse and the freedom to translate the
starting point by $\lambda X$. The phases then split into homogeneous
parts in \emph{both} $X$ and $Y$, and one part dominates except at
boundedly many separated radii. This explains why a nonhomogeneous
equation for the arc, such as
$(1-y_1^3-y_2^3)^2=4y_1^3y_2^3$ for $p=3/2$, causes no difficulty
even for progressions of length seven.

The same finite difference explains the obstruction of Bourgain
\cite{Bourgain1986} and its extension to all integers $1\le p<n$
in \cite[Proposition~4.1]{DurcikKovacRimanic2018}. For odd $p$, the sum
of the $p$th powers of the coordinates of $y$ can differ from
$\|y\|_{\ell^p}^p$. Compare the use of all sign patterns in the proof
of \cite[Theorem~2]{KS}. Here we can work coordinatewise.
For any integer $1\le p<n$, put $\rho=2^{-p-2}/d$ and take
\[
 A=\{x\in\mathbb R^d:\operatorname{dist}(x_i^p,\mathbb Z)\le\rho
                       \text{ for every }i\}.
\]
We have $\overline\delta(A)\ge\rho^d$. Indeed, by concavity
of the $p$th root, the initial segment from $k^{1/p}$ to
$(k+\rho)^{1/p}$ occupies at least a fraction $\rho$ of each interval
$[k^{1/p},(k+1)^{1/p}]$, $k\ge0$. Taking $p$th differences in
each coordinate of an $n$-term progression in $A$ with step $y$ gives
$\operatorname{dist}(p!y_i^p,\mathbb Z)\le2^p\rho$. Taking absolute
values before summing yields
\[
 \operatorname{dist}(p!\|y\|_{\ell^p}^p,\mathbb Z)\le d2^p\rho=1/4,
\]
so all gaps $\lambda$ with $p!\lambda^p\in\mathbb Z+1/2$ are missed.
For $p=1$ the same set also misses half-integer gaps in the supremum norm.

For a finite-field analogue of the degree cutoff, Cook and Magyar
\cite{CM} count progressions whose differences lie in a homogeneous
level set under rank and characteristic hypotheses.

We give the comparison in Section~\ref{density} after some preliminaries.
The longer part concerns Theorem~\ref{arc}.
Section~\ref{scales} reduces it to two estimates for inputs given
by polynomial nilsequences on small squares. Section~\ref{order}
obtains a uniform order $s$ by studying the joint distribution on
a short arc. Section~\ref{change} shows that the progression average
is unchanged when the local projections are taken on squares of
side $r^{3/4}$ instead of $r$, up to dyadic rounding, as $r\to0$. The proofs
use the inverse theorem of Green, Tao, and Ziegler \cite{GTZ}
and polynomial exhaustion \cite{PET,BL}. For uniformity estimates
for polynomial progressions of distinct degrees over local fields,
see Krause, Mirek, Peluse, and Wright \cite{KMPW}. Here all the shifts
are multiples of a single curve. All complexity bounds are qualitative.

\section{Polynomial orbits and uniformity}\label{pre}

A nilmanifold $G/\Gamma$ will always be compact, with $G$ connected,
simply connected and nilpotent and $\Gamma$ discrete. We use Haar
probability on compact homogeneous spaces and metrics induced by
right-invariant Riemannian metrics. We recall the standard Mal'cev
coordinate conventions \cite{CG,GT,GTZ}. Exponential coordinates identify
$G$ with its Lie algebra $\mathfrak g$, multiplication being given by
the finite Baker--Campbell--Hausdorff formula. Rational subalgebras
exponentiate to closed connected subgroups with cocompact induced
lattices. A horizontal character is a homomorphism
$\xi:G\to\mathbb R$ integral on $\Gamma$. We identify it with
$d\xi$ on the algebra, where it kills all brackets. Kernels will
always mean real kernels.

We use polynomial nilsequences $F(p(x)\Gamma)$, where $F$ is Lipschitz
and $\log p$ is a polynomial in the ordinary sense. We measure its
degree by total degree and use $\|\cdot\|_{\rm coef}$ for the
largest absolute value of a coefficient. Bounded complexity
means a finite choice of nilmanifolds and uniform bounds on degrees
and Lipschitz norms, including supremum norms. There is \emph{no}
bound on polynomial coefficients. This convention is stable under
affine substitution, products and conjugation. A finite list of models
can always be replaced by its product. Write $G_{(i)}$ for the lower
central series, beginning with $G_{(1)}=G$. In a basis adapted to
this series the coordinates in $G_{(i)}/G_{(i+1)}$ have weight $i$.
The condition that degree in weight $i$ be at most $Di$ is preserved
by products, inverses and passage between logarithmic and ordered
Mal'cev coordinates, since bracket weights add or increase.

\subsection{Interpolation at integers}
We use a suspension twice, adapting the semidirect product
construction in \cite[Proposition~C.2]{GTZ}.
It passes from discrete to real variables and later allows us to
average over lattice choices. Put
$\theta(x)=(1-|x|)_+$. Rounding $x$ to an integer $m$ with probability
$\theta(x-m)$ changes its value by at most one. These laws depend
Lipschitz continuously on $x$ in total variation.

\begin{lemma}\label{interpolate}
For $i=1,\ldots,h$ let $m_i$ be the rounding of the polynomial
$q_i(x,m_1,\ldots,m_{i-1})$, using fresh randomness at each step.
For a polynomial map $P$ the function
\[
 x\longmapsto\mathbb E\,F(P(x,m_1,\ldots,m_h)\Gamma)
\]
is a polynomial nilsequence. Its complexity is bounded in terms of
the original model, the Lipschitz norm, $h$, and the degrees alone.
The same holds with extra factors testing any specified residues
of the $m_i$ modulo fixed integers.
\end{lemma}
\begin{proof}
Residues are read off circle coordinates $m_i/N\bmod1$ with
Lipschitz tests on the finitely many possible values. Eliminate
the last variable first, writing the earlier variables collectively
as $x$ and $q=q_h$. Take $D\ge\max(1,\deg\log P)$. The group $K$
of polynomial maps $p:\mathbb R\to G$ with degree at most $Di$ in
weight $i$ is stable under $T_up(w)=p(w+u)$. The semidirect product
\[
 H=K\rtimes\mathbb R,\qquad
 (p,u)(p',u')=(p\,T_up',u+u')
\]
is simply connected and nilpotent. Indeed, give the translation
generator weight one and $w^j X$ weight $(D+1)i-j$ if $X$ has
weight $i$. Translation acts infinitesimally by differentiation,
so brackets respect these positive weights.

There is a lattice $\Lambda$ in $H$ whose elements $(p,u)$ have
$u\in\mathbb Z$ and $p(\mathbb Z)\subset\Gamma$. In fact take
the semidirect product of $\mathbb Z$ acting on $\exp(NA)$, where
$A$ is the integer span of the monomials $w^jX$ above in a rational
Mal'cev basis. A sufficiently divisible $N$ clears the denominators
in the group law and the ordered coordinates, giving a subgroup
with the required evaluations. It is invariant under integer
translations, and reducing the coordinates in increasing weight
gives cocompactness.

The function
\[
 \Phi((p,u)\Lambda)=\sum_{m\in\mathbb Z}
           \theta(u-m)F(p(m-u)\Gamma)
\]
is well defined. Right multiplication by $(p',u')\in\Lambda$
reindexes the sum and inserts $p'(m)\in\Gamma$ on the right.
It is Lipschitz by local sections and compactness, since the sum
is locally finite. Evaluate at
$(w\mapsto P(x,w+q(x)),q(x))$. This map is polynomial in exponential
coordinates by the triangular group law, and gives precisely the
desired average in the last variable. Iteration proves the lemma.
\end{proof}

\subsection{Local direct and inverse estimates}
Write $\Delta_h f(x)=f(x)\overline{f(x+h)}$ and use several
subscripts for iterates. For compactly supported bounded functions put
\[
 \|f\|_{U^k(\mathbb R^a)}^{2^k}
  =\int_{(\mathbb R^a)^k}\int_{\mathbb R^a}
      \Delta_{h_1,\ldots,h_k} f(x)\,dx\,dh .
\]
On a torus use Haar probability throughout. We use the
Gowers--Cauchy--Schwarz inequality for the associated multilinear
cube integral and invariance under linear modulations for $k\ge2$
\cite{ET,Gowers}.

\begin{lemma}\label{inverse}
Suppose $|f|\le1$ on a fixed box and $f=0$ elsewhere.
\begin{enumerate}
\item For nilsequences $W$ of bounded complexity there is $q\ge2$
such that for every $\epsilon>0$
\[
 \left|\int_{\mathbb R^a} fW\right|\le
 \epsilon+C_\epsilon\|f\|_{U^q(\mathbb R^a)} .
\]
\item In dimension two, if $\|f\|_{U^k}\ge\delta>0$ for fixed
$k\ge2$, some nilsequence $W$ bounded by one satisfies
$|\int_{\mathbb R^2} fW|\ge c>0$. Its complexity and $c$ depend
only on the box, $k$ and $\delta$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (1) we use cube completion as in
\cite[Propositions~11.2 and 11.5]{GTLinear}. Take $q>Db$, where $D\ge1$ bounds the degree and $b$
the step. In $G^{\{0,1\}^q}$ the tuples of degree at most $Di$
in weight $i$, as multilinear polynomials of the Boolean variables,
form a connected rational subgroup. Its compact image in the product
nilmanifold contains every cube $(p(x+\omega\cdot h)\Gamma)_\omega$.
On this image the other vertices determine the origin. Indeed the
pointwise quotient of two lifts agreeing at the nonzero vertices
modulo the lattice
has integral ordered coordinates at the nonzero vertices. Since each
coordinate has degree $<q$, its alternating sum vanishes, giving
integrality also at the origin.

By compactness the completion map is continuous. Stone--Weierstrass
therefore approximates $W(x)$ uniformly by finite sums of products
of bounded functions of $x+\omega\cdot h$, $\omega\ne0$, for all
$x,h$. The bounds are uniform by precompactness of the tests.
Average the increments against smooth compactly supported probability
densities and cut the other functions off on a fixed larger box.
Fourier inversion writes each modulation of $h_i$ as a product of
modulations at $x$ and $x+h_i$. The cube inequality gives (1).

For (2) we pass from a continuous function to a discrete sequence
as in the one-dimensional inverse theorem \cite[Theorem~2]{TaoReal}.
Rescale to $Q$ and put
\[
 a_m=M^2\int_Q f(x)\prod_{i=1}^2\theta(Mx_i-m_i)\,dx,
       \qquad m\in\{0,\ldots,M\}^2,
\]
extending by zero. The discrete cube sum of $a$, divided by
$M^{2(k+1)}$, converges to $\|f\|_{U^k}^{2^k}$. This follows by
Riemann sums for continuous functions supported inside $Q$, then by
$L^1$ approximation. Indeed $M^{-2}\sum_m|a_m|\le\|f\|_1$ and
telescoping costs $O_k(\|f-\widetilde f\|_1)$ in both averages.

We use the digit encoding of Green and Frantzikinakis described
in \cite{TaoDigits}. Encode $m$ as $1+m_1+Bm_2$ with $B=(k+2)(M+1)$, padding by zeros
on $[N]$, $N=B(M+1)$. This preserves exactly the nonzero cube
summands. In each affine vertex identity the error in the first
digit is a multiple of $B$ of modulus $<B$. Thus the interval
$U^k[N]$ norm is bounded below for large $M$. By the interval
inverse theorem \cite[Conjecture~1.2 and Theorem~1.3]{GTZ} the
encoded sequence correlates with a nilsequence of bounded complexity.
For $k<4$ one can first raise the order to four by monotonicity on
a cyclic group of order $32N$, with comparable normalizations.
The affine coding gives a correlate $F(P(m)\Gamma)$ with $P$
polynomial on real variables, since integer powers of a fixed group
element extend to a one-parameter subgroup. If $W$ is the interpolation
in Lemma~\ref{interpolate} with the two roundings of $Mx$, then
\[
 \frac1N\sum_{m\in\{0,\ldots,M\}^2} a_m F(P(m)\Gamma)
        =\frac{M^2}{N}\int_Q f(x)W(x)\,dx .
\]
Since $N\asymp_k M^2$, this proves (2).
\end{proof}

We use only the qualitative inverse theorem, with the corrections
listed in \cite{GTZ}. For quantitative bounds on intervals see
Leng, Sah, and Sawhney \cite{LSS}. For inverse theorems on compact
abelian groups, including the passage from nilspaces to nilmanifolds,
see \cite{CGS,CS}.

\subsection{Equidistribution on boxes}
For polynomial orbits on nilmanifolds, the reduction to horizontal
characters goes back to Leibman \cite{LeibmanOrbit} in the discrete
setting. Green and Tao \cite{GT} gave a quantitative version.
For dilations of polynomial curves see Bj\"orklund and Fish \cite{BF},
and for analytic curves and shrinking segments see Kra, Shah, and
Sun \cite{KSS}. Here the coefficients may vary with the box and its
sides may shrink at independent rates.
Throughout, $\operatorname{osc} f=\sup_{z,z'}|f(z)-f(z')|$
on the indicated domain.

\begin{lemma}\label{haar}
On a fixed box $\Omega\subset\mathbb R^a$ with interior, let the
log coordinates of $p_\nu:\Omega\to G$ be linear combinations of
\[
 \prod_{i=1}^a \phi_i(u_{i,\nu}+r_{i,\nu}z_i),
 \qquad \phi_i\in\mathcal F_i ,
\]
where each $\mathcal F_i$ is a fixed finite set of real analytic
functions on an open interval. In each coordinate either the
argument is $z_i$ on a compact subinterval, or $0<r_{i,\nu}\to0$
and $u_{i,\nu}$ stays in a compact subinterval.
If $\operatorname{osc}\xi(p_\nu)\to\infty$ for every nonzero
horizontal character, the joint distribution of $(z,p_\nu(z)\Gamma)$,
for uniform $z\in\Omega$, converges to the product with Haar probability.
\end{lemma}
\begin{proof}
We record the compactness behind the assertion. Uniformly bounded
functions of the indicated form have subsequences converging smoothly
to analytic limits, polynomial in the shrinking variables. In one
shrinking variable take a basis of the fixed analytic span. Some
finite jet of order $J$ at any allowed center determines the
coefficients with a uniformly bounded inverse on its image, by
analyticity and compactness. If their maximum modulus is $M$,
the Taylor polynomial in $z$ has coefficient norm at least
$c r^J M$ and error $O(r^{J+1}M)$ in each fixed $C^k$ norm on bounded
intervals. Polynomial norm equivalence gives $M=O(r^{-J})$ for bounded
functions. The Taylor polynomials are then bounded and the errors
tend to zero, even on larger fixed intervals. For several variables
take products of orthonormal bases on the component intervals.
The same one-variable argument applies to these bases since $L^2$
also gives polynomial norm equivalence. The assertion holds equally
for finite lists enlarged by products and derivatives.

Induct on dimension and disintegrate any subsequential limit as
$dz\,\sigma_z$, writing $dz$ for normalized measure. The trivial group
starts the induction. Otherwise the largest supremum norm $M_\nu$ of
the right logarithmic derivatives $(\partial_i p_\nu)p_\nu^{-1}$
tends to infinity, by any nonzero horizontal character.
Choose a maximizing $i$ along a subsequence. By the finite Lie series
and the preceding compactness, this derivative divided by $M_\nu$
converges smoothly along a further subsequence to an analytic $V$
of supremum norm one. The differential equation in $s$ gives
\[
 p_\nu(z+s e_i/M_\nu)p_\nu(z)^{-1}\ \longrightarrow\ \exp(sV(z))
\]
locally uniformly in the interior. Translating $z$, first for rational
$s$ and then by continuity, gives invariance of $\sigma_z$ under
$\exp(\mathbb R V(z))$ almost everywhere, with $V(z)\ne0$.

Projection modulo each rational central line gives Haar conditional
measures by induction, since characters lift. There are only countably
many such lines. If the center has dimension at least two, every
character of the central torus is trivial on some such line. The
projections therefore determine every central Fourier component,
which suffices by Fej\'er approximation.

If the center has dimension one, averaging its translates of
$\sigma_z$ gives Haar probability. Thus each nonzero central Fourier
component is dominated in absolute value by Haar probability. Its
$L^2$ density is fixed by $\exp(\mathbb R V(z))$ and transforms by
a nontrivial central character. Such a density vanishes by the
Mautner phenomenon \cite{Moore}. Indeed, in a
continuous unitary representation any vector fixed by $\exp(\mathbb R W)$
with $W\ne0$ is fixed by a nonzero central one-parameter subgroup.
For noncentral $W$ choose $Y$ with $[W,Y]\ne0$ and take $k$ maximal
with $(\operatorname{ad}W)^kY\ne0$. By unitarity the limit
\[
 \exp(TW)\exp(sT^{-k}Y)\exp(-TW)
 \ \longrightarrow\ \exp\big(s(\operatorname{ad}W)^kY/k!\big)
 \qquad(T\to\infty)
\]
fixes the vector. The new generator lies strictly deeper in the
lower central series. Iteration proves the assertion.
\end{proof}

We will use two consequences. For a fixed tolerance and a precompact
family of continuous tests, finitely many nonzero characters and a
fixed lower bound on their oscillations suffice for approximation
by Haar to that tolerance, on fixed boxes or on all sufficiently
small boxes of the specified type. Otherwise exhaust the characters
and take a counterexample sequence with thresholds tending to infinity.
Also, in a fixed finite-dimensional analytic span on $I$, for any
fixed basis containing $1$, the oscillation on each interval of length
$\ell$ is at least $c\ell^J$ times the maximum nonconstant coefficient,
for some $J$. This is the same Taylor argument modulo constants.

\section{Comparison of dilates}\label{density}

We first prove the estimate for a single orbit. A tuple is called
separated here if its $j$th coordinate is a function of $X+jY$,
$0\le j<n$, with $X,Y\in\mathbb R^2$.

\begin{lemma}\label{one}
Under the hypothesis of Proposition~\ref{compare}, let
$h(X,Y)=(p_j(X+jY))_j$ be polynomial in $G=\prod_jG_j$, with
product lattice $\Gamma$. For each $\tau>0$ only boundedly many
radii in a separated list as in that proposition satisfy
\[
 \left|\int_{\mathbb R^2}\int_Q
 F(h(\lambda X,\lambda Y)\Gamma)\,dX\,d(\mu-\beta)(Y)\right|>\tau .
\]
Here $F$ is Lipschitz on $G/\Gamma$. The bound is uniform at
bounded complexity.
\end{lemma}
\begin{proof}
First, restriction to $Q\times\gamma(I)$ modulo constants is
injective on the space of polynomials
$P(X,Y)=\sum_j P_j(X+jY)$ homogeneous of any fixed degree $m>0$.
Indeed constancy there forces every $X$-derivative of first order
to vanish identically, by homogeneity and the open cone swept out
by dilates of a curved arc. Thus $P$ depends only on $Y$. If $m<n$,
the hypothesis applies. If $m\ge n$, the terms of $Y$-degree
$l=0,\ldots,n-1$ vanish. Taking each $P_j$ homogeneous of degree
$m$ and setting $Y=zX$ gives $\sum_j j^lP_j(X)=0$ for those $l$,
so Vandermonde inversion finishes the proof.

Induct on the dimension of a connected rational subgroup $H\le G$
containing the range of $h$, initially $G$. The constant case is
clear. To normalize $h(0,0)=1$, multiply on the right by an element
of $H\cap\Gamma$ to put the value in a fixed compact set, then
absorb that value on the left into the test. This preserves separation.
At an exceptional radius at least one of the two probability averages
differs from Haar on $H/(H\cap\Gamma)$ by more than $\tau/2$.
Lemma~\ref{haar}, including the weight $\chi$ in the test, supplies
a character $\xi$ from a fixed finite list with bounded oscillation
on the corresponding domain.

Extend $d\xi$ linearly to $\mathfrak g$ and write
$\xi(h(X,Y))=\sum_{m\ge1}P_m(X,Y)$ in homogeneous parts. Each
$P_m$ has the form just considered. Thus its coefficient norm is
controlled by its oscillation on either domain. Except at boundedly
many radii, the largest nonzero $\lambda^m\|P_m\|_{\rm coef}$
dominates all the others by any prescribed fixed factor, by pairwise
comparison of distinct powers. Discard these exceptions for the whole
finite list. The triangle inequality now bounds every coefficient
of $\xi(h(\lambda X,\lambda Y))$ for the witnessing character,
also trivially if all parts vanish.

Group the remaining exceptional radii by their character, and in
each group take the largest $\lambda_*$. On the finite-dimensional
space of separated $\operatorname{Lie}H$-valued polynomials of the
given degree vanishing at zero, take a fixed linear right inverse of
$d\xi$ on its image. This gives a separated lift $B$ of
$\xi(h(\lambda_*X,\lambda_*Y))$ with bounded coefficients, since
$\log h(\lambda_*X,\lambda_*Y)$ is already a lift. Replace $h$ by
\[
 h'(X,Y)=\exp\big(-B(X/\lambda_*,Y/\lambda_*)\big)h(X,Y).
\]
It is separated, of bounded degree, and takes values in $\ker\xi$.
At $\lambda\le\lambda_*$ the cost is $O(\lambda/\lambda_*)$ by
$B(0,0)=0$ and right invariance of the metric. Discard boundedly
many radii near $\lambda_*$ and apply induction with $\tau/2$.
\end{proof}

\subsection{Local projections}
We use one Hilbert space to compare many grids. For the use of
ultraproducts to isolate the structured part of a function in higher
order Fourier analysis, see \cite{CS,Szegedy}. On the square torus
$\mathbb T=(\mathbb R/L\mathbb Z)^2$ of fixed side $L$ with Haar
probability, take sequences bounded in $L^2$, with inner product the
limit of their inner products along a fixed free ultrafilter. Divide
by sequences of limiting norm zero and complete. We suppress the
sequence index and understand all limits of sequences in this sense.
We call an element bounded if it admits a uniformly bounded
representative. Inequalities between meshes are understood on a
set of indices in the ultrafilter. Averages
with marginals dominated by a fixed multiple of Haar measure pass
to bounded elements by telescoping. An
infinitesimal mesh is a sequence of dyadic side lengths $r=L2^{-k}$
tending to zero. We allow fixed meshes too. We use the elementary
diagonal principle that countably many limiting conditions can be
imposed successively. At index $\nu$ impose the first $m$ conditions
to accuracy $1/m$ for the largest feasible $m\le\nu$. If each fixed
$m$ is feasible on a set in the ultrafilter, these choices tend to
infinity along it.

Let $V_r$ be the closed span of sequences given on the grid of side
$r$ by nilsequences of bounded complexity. Bounds are uniform in
the sequence index and the squares, but each square has its own
formula. We call such sequences generators of $V_r$. Let $P_r$ be orthogonal projection onto $V_r$. Put
\[
 d_r^k(f)^{2^k}=\mathbb E_{B}\,
     \|1_Q(\cdot)f(z_B+r\,\cdot)\|_{U^k(\mathbb R^2)}^{2^k},
\]
where $B=z_B+rQ$ ranges over the grid. We use this notation both
at each index and for the limit. On uniformly bounded sets the
expression is continuous in $L^2$ uniformly in $r$, by telescoping
the cube and using bounded rescaled increments.

\begin{lemma}\label{spaces}
The projections preserve the bound $|f|\le1$. Bounded elements
of $V_r$ form a self-adjoint algebra invariant under arbitrary
sequences of translations. For $r\le R$ we have $V_R\subset V_r$,
with equality for bounded $R/r$. For bounded $f$,
\[
 f\perp V_r\quad\Longleftrightarrow\quad
 d_r^k(f)=0\quad\text{for all fixed }k\ge2.
\]
\end{lemma}
\begin{proof}
Finite sums and products of the generators are again generators,
as are their pointwise projections onto the closed unit disk.
Clipping approximants to $P_r f$ cannot increase their distances
to $f$, so by Pythagoras they still converge to $P_r f$.
Uniformly bounded $L^2$ limits have representatives with the same
bound. Indeed take a subsequence with successive distances $<2^{-j}$
and at index $i$ use the last of the first $i$ terms up to which all
those inequalities hold at that index. The chosen lengths tend to
infinity along the ultrafilter. This proves contraction and permits
bounded approximation, giving the algebra assertion.

Restriction gives nesting. Translation or combination of boundedly
many adjacent cells only requires cutting a square into boundedly
many rectangles. Their indicators can be approximated uniformly in
$L^2$ in cell coordinates by Lipschitz cutoffs, which are torus
nilsequences on the cell by periodic extension with a margin. This
proves the remaining invariances. Finally Lemma~\ref{inverse}(1)
gives orthogonality when all the means vanish. Otherwise a positive
fraction of the cells admit correlates by Lemma~\ref{inverse}(2).
Adjust their phases individually and use zero on the other cells.
\end{proof}

We recall an elementary linear estimate used twice below. For
bounded functions on fixed boxes in the plane, extended by zero,
and distinct nonzero real $b_i$,
\begin{equation}\label{linear}
 \left|\int_{\mathbb R^2}\int_{\mathbb R^2}
       f(X)W(Y)\prod_{i=1}^{m}G_i(X+b_iY)\,dX\,dY\right|
 \le C\|f\|_{U^{m+1}(\mathbb R^2)}.
\end{equation}
The constant depends only on the boxes, the bounds, $m$, and
upper bounds for $|b_i|$ and $|b_i|^{-1}$. First remove $W$ by Cauchy--Schwarz in $Y$, writing
the second base point as $X+h$. Then remove each slope $b$ by
Cauchy--Schwarz in $Z=X+bY$ and the earlier increments, writing
the second parameter as $Y+w$. The target acquires the increment
$-bw$. The base and singleton target vertices bound all previous
increments, and the factor removed bounds $Z$. After each squaring
extend the outer integration to the full spaces by positivity,
except at the last step where $Z$ stays in a fixed box. There the
change $X=Z-bY$ gives the full cube integral times a bounded factor.

\begin{proof}[Proof of Proposition~\ref{compare} assuming Theorem~\ref{arc}]
Suppose there are arbitrarily long lists of exceptional radii, with
inputs depending on the list. Work on $Q$ as the fundamental domain
of the unit torus, using zero extension for the Euclidean averages.
Choose from the lists sequences $\lambda_1,\lambda_2,\ldots$ tending
to zero with $\lambda_{i+1}/\lambda_i\to0$ for each fixed $i$.
For example, in a list of length $N$ take positions
$i\lfloor\sqrt N\rfloor$ whenever available. Choose dyadic
$r_i\in(\lambda_i/2,\lambda_i]$.

For $\sigma=\mu,\beta$, in the limit we have
\[
 T_{\lambda_i,\sigma}(\mathbf f)=
 T_{\lambda_i,\sigma}(P_{r_i}\mathbf f),
\]
where projections act componentwise. Indeed a slot orthogonal to
$V_{r_i}$ kills the average. Split according to the square containing
that vertex, translate its corner to zero and dilate by $1/\lambda_i$.
The other inputs may be restricted to fixed boxes. For all but a
vanishing fraction of squares the rescaled target has arbitrarily
small $U^s$ and $U^n$ norms by Lemma~\ref{spaces}, since the extra
scale factor lies in $[1/2,1]$. Apply Theorem~\ref{arc} for $\mu$
and \eqref{linear} for $\beta$, translating the starting variable
back if necessary. Each square has weight $O(\lambda_i^2)$ and the
sum of the weights is bounded.

The projections $P_{r_i}\mathbf f$ converge in $L^2$ as $i\to\infty$
by nesting. Thus a single tuple of generators $\mathbf b$ bounded
by one on the grid $r_{i_0}$ approximates all sufficiently late
projections closely enough to retain discrepancy $>\eta/2$.
But for such generators the number of discrepancies of that size
at radii $\lambda\le r_{i_0}$ is uniformly bounded. Indeed average
the change of variable $x=z+\lambda X$ over $X\in Q$. Outside
a strip of measure $O(\lambda/r_{i_0})$ along grid boundaries all
arguments stay in the cell of $z$ for $z\in Q$. Include also
$(Q-\lambda Q)\setminus Q$ in the error. For fixed $z\in Q$ extend
that cell's formulas and apply Lemma~\ref{one} to $(p_j(z+X+jY))_j$ with
$\tau=\eta/4$. The strip errors sum to $O(1)$ and integrating the
exceptional count in $z$ gives the asserted bound. This contradicts
the conclusion for arbitrarily many fixed indices $i$.
\end{proof}

\section{From small squares to the whole torus}\label{scales}
On the torus of side $L$, write
\[
 T(\mathbf f)=\int_I\int_{\mathbb T}\prod_{j=0}^{n-1}
 f_j(x+j\gamma(t))\,dx\,\chi(t)\,dt,\qquad
 A(r)=T(P_r\mathbf f).
\]
We isolate the two assertions to be proved in the next sections.
All inputs are bounded by one, and all meshes in the assertions
are infinitesimal.

\noindent\textbf{(I)} For some $s=s(n)\ge2$, if $b_j\in V_r$ for all $j$, then
\begin{equation}\label{local}
 |T(\mathbf b)|\le C\min_j d_{r^3}^s(b_j).
\end{equation}
\noindent\textbf{(II)} If $R$ is the largest dyadic mesh at most $r^{3/4}$, then
\begin{equation}\label{move}
 A(r)=A(R).
\end{equation}

Here $L$ is a fixed power of two, so $r^3$ is again a dyadic mesh.
Constants may depend on $L,n$ and the arc. In (I) independence of
the complexity of the generators is essential. In (II) we will be
free to use uniformity norms of arbitrarily high fixed order.
The powers are chosen for convenience. A square of side $r^3$ fits
well inside the normal scale $r^2$ of a short curved arc, whereas
on an interval of length $r^{3/4}$ the error of tangent approximation
is $o(r)$.

\subsection{Two orthogonal inputs}
We first prove a cancellation valid at \emph{every} mesh $r$.
If two slots lie in $V_r^\perp$ and all the others in $V_r$, then
$T(\mathbf f)=0$.

For $|f|\le1$ and $k\ge2$ we have, before taking limits,
\begin{equation}\label{broad}
 \int_{\mathbb T} d_r^k(\Delta_w f)^{2^k}\,dw
 \le C_k d_r^{k+1}(f)^{2^k}.
\end{equation}
Put $D_h=\{X:X+\omega\cdot h\in Q\text{ for all }\omega\in\{0,1\}^k\}$
and $G_h=\Delta_{rh_1,\ldots,rh_k}f$. The left side is
\[
 \int_{(\mathbb R^2)^k}
 \mathbb E_B\left(\int_{D_h}G_h(z_B+rX)\,dX\right)
 \overline{\int_{\mathbb T}G_h(x)\,dx}\,dh .
\]
Apply Cauchy--Schwarz in $B,h$, using bounded support in $h$.
The mean square of the first factor integrates to
$d_r^{k+1}(f)^{2^{k+1}}$ by expanding the last increment.

Make one orthogonal slot $j$ stationary by a translation and
remove it by Cauchy--Schwarz in the starting point. On expanding
with parameters $t,u$ and translating to the other orthogonal
slot $i$, we obtain
\[
 |T(\mathbf f)|^2\le
 \int_{I^2}\left|\int_{\mathbb T}
 \Delta_{(i-j)(\gamma(u)-\gamma(t))}f_i(x)\,B_{t,u}(x)\,dx\right|
 \chi(t)\chi(u)\,dt\,du .
\]
Here $B_{t,u}$ is a product of translates of the remaining factors
and their conjugates, hence belongs to $V_r$ for \emph{any}
sequences of parameters. The displayed shift has a fixed absolutely
continuous law since the Jacobian is nonzero off the diagonal.
Thus by \eqref{broad} and Lemma~\ref{spaces}, each fixed local norm
of the difference tends to zero in probability, first truncating
the density if necessary. A positive limiting right side would
allow choices of $t,u$ with pairing bounded below and all local
norms tending to zero. Indeed impose the first $m$ bounds with
tolerance $1/m$ and let $m$ tend to infinity sufficiently slowly.
Lemma~\ref{spaces} gives the contradiction.

\subsection{Gaps in the range of the energy}
We regard the progression average as a function of one real
variable, the energy of the projected tuple. For a mesh $r$ put $e(r)=\sum_j\|P_r f_j\|_2^2$. If $t\le r$, then
\[
 E=e(t)-e(r)=\sum_j\|(P_t-P_r)f_j\|_2^2 .
\]
We claim that
\begin{equation}\label{flat}
 |A(t)-A(r)|=o(E)\qquad(E\downarrow0)
\end{equation}
uniformly. Expand in the differences $b_j=(P_t-P_r)f_j$.
Terms with one difference vanish by translation invariance and
orthogonality. Indeed one can even choose a parameter maximizing
the inner pairing up to a vanishing error at each index.
Terms with two differences vanish by the preceding argument.

For the other terms retain any three differences and put
$a_i=|b_i|$, $z_i=x+i\gamma(u)$. For distinct indices
\[
 \mathbb E\,a_i(z_i)^{3/2}a_j(z_j)^{3/2}=o(E).
\]
In fact convolution by the law of $(j-i)\gamma(u)$ is compact on
$L^2(\mathbb T)$. Its product with its adjoint is convolution by
an $L^1$ density by the same Jacobian calculation, so its Fourier
multipliers tend to zero. Each $a_i^{3/2}/\sqrt E$ is bounded in
$L^2$ since $a_i\le2$, and has $L^1$ norm at most $E^{1/4}$.
Thus the assertion follows by finite Fourier truncation, uniformly
before passage to the limit. The geometric mean of the three
pairwise products is exactly the product of the three absolute
differences. H\"older gives \eqref{flat}.

\begin{proposition}\label{all}
Assuming {\rm(I)} and {\rm(II)}, $A(r)$ is constant on the
infinitesimal meshes, and $T(\mathbf f)=T(P_L\mathbf f)$.
\end{proposition}
\begin{proof}
By (II) and nesting we have
\begin{equation}\label{interval}
 A(t)=A(v)\qquad(t\le v\le t^{1/4}).
\end{equation}
Indeed a fixed number of iterations takes $t$ to a mesh $w\ge t^{1/4}$.
Apply the same identity starting at $t$ to $P_v\mathbf f$ to get
$A(v)=A(w)$. This holds for every bounded tuple.

Fix any two infinitesimal meshes and consider all dyadic meshes
between them, including the endpoints. The tuples $P_r\mathbf f$
are functions of $e(r)$ alone and extend continuously in $L^2$ to
the closure $K$ of the energy range, since their squared distance
is the energy difference. Write $\mathbf b(e)$ for this extension
and $a(e)=T(\mathbf b(e))$. The bound \eqref{flat} extends to $K$.
If $a$ is nonconstant, there must be a gap $(e_-,e_+)$ in $K$ with
$a(e_-)\ne a(e_+)$. Indeed otherwise extend $a$ constantly across
all gaps. The extension still satisfies \eqref{flat} since two points in
different gaps can be moved to the nearer endpoints without
increasing their distance. Its derivative is therefore zero
everywhere in the interior.

Write $\mathbf b^\pm=\mathbf b(e_\pm)$ and $\mathbf h=\mathbf b^+-\mathbf b^-$.
Call a mesh coarse if its energy is at most $e_-$ and fine if it is
at least $e_+$. These exhaust the meshes between the endpoints.
By nesting, $P_r\mathbf h=0$ on the coarse side, while
$P_t\mathbf b^\pm=\mathbf b^\pm$ on the fine side.
Consequently every coarse $r$ and fine $t$ satisfy $r>t^{1/4}$,
by applying \eqref{interval} to $\mathbf b^\pm$.

Now consider the single test
\[
                      \max_j d_{v^3}^s(h_j).
\]
For coarse $v$ it vanishes by Lemma~\ref{spaces}, since $v^3$
is still coarse. Indeed $v^3$ lies above every fine mesh by the
strict separation just proved. For fine $v$ the test is at least
some fixed $c>0$, by telescoping $a(e_+)-a(e_-)$ and applying (I)
with $h_j$ in slot $j$, rescaled by two.
Fix bounded representatives of $\mathbf h$. At each sequence index
go from the coarser endpoint to the finer one and take the first
mesh where the test exceeds $c/2$, using the actual finite grid
averages. Such a crossing exists on a set in the ultrafilter.
Its limiting test value is at least $c/2$ and the preceding
one is at most $c/2$. The selected mesh is therefore
fine and its immediate predecessor coarse, contradicting
$V_v=V_{2v}$. Thus $a$ is constant.

For a sufficiently fine sequence of meshes, cell means approximate
the original inputs in $L^2$, so $P_r\mathbf f=\mathbf f$.
At the other end, $V_r=V_L$ for every fixed mesh. Hence by
Lemma~\ref{spaces} all the norms $d_r^k(f_j-P_L f_j)$ vanish
for fixed $r,k$. By a diagonal choice of an infinitesimal mesh
decreasing sufficiently slowly they still vanish for every fixed
$k$. At that mesh $P_r\mathbf f=P_L\mathbf f$. This proves both
assertions.
\end{proof}

\begin{proof}[Deduction of Theorem~\ref{arc} from {\rm(I)} and {\rm(II)}]
Work first on the torus. If the theorem fails, take bounded inputs
along which the average stays bounded away from zero and a fixed
slot $f$ has limiting torus $U^s$ norm zero. Then $b=P_L f$ has the
same vanishing property. Indeed the dual cube average formed from
$b$ at all vertices except the origin belongs to $V_L$. To see this,
approximate the integral in $L^2$ by the mean of $M$ independent samples of the
increments, with expected squared error at most $1/M$.
Choose the samples separately at each index. Each sample is a
product of translates, so closure gives the assertion. Thus orthogonality permits
replacing $b$ by $f$ at the origin and the cube inequality applies.

For any fixed small mesh $l$, $d_l^s(b)=0$. Approximate each cell
indicator in $L^1$ by trigonometric polynomials, use modulation
invariance and then lift the cube to that cell. The lift is valid
when $2l<L$ since each two-dimensional face has alternating sum a
period of size at most $2l$ in each coordinate. Choose $r$ decreasing
so slowly that $d_{r^3}^s(b)=0$. Applying (I) to $P_L\mathbf f$
contradicts Proposition~\ref{all}. Finally, for functions supported
in a fixed square choose $L$ large enough to lift both the cubes
and all the progression arguments starting in that square without
wraparound. The normalizations differ only by fixed factors.
\end{proof}

\section{A uniform order on short arcs}\label{order}
We prove \eqref{local}. After removing smoothly convergent factors on a short
arc, we obtain along a subsequence a joint orbit equidistributed in
a subgroup projecting onto every pair of factors.
This observation has two uses. It bounds the step and degree that can
affect a single input, and it lets us estimate the conditional average
without any dependence on the dimension of that subgroup.

\subsection{The conditional average}
Let $G=\prod_{j=0}^{n-1}G_j$, $\Gamma=\prod_j\Gamma_j$, and let $H$
be a connected rational subgroup projecting onto each pair of factors.
Denote coordinate projections by $\pi_j$. We call the image of
$H/(H\cap\Gamma)$ in the product nilmanifold, with its Haar probability,
the joining. The input to be estimated is numbered zero in this lemma.

\begin{lemma}\label{conditional}
Suppose the $G_j$ have step at most $b$ and the $F_j$ are Borel with
$|F_j|\le1$ on
$G_j/\Gamma_j$. Under Haar probability on $H/(H\cap\Gamma)$, let
$B$ be the conditional mean of $\prod_{j\ne0}F_j$ given the zeroth
coordinate, using the fiber measures below. For every polynomial
$p:\mathbb R^2\to G_0$ of degree at most $D$ and bounded $f$
supported in $Q$,
\[
 \left|\int_Q f(X)B(p(X)\Gamma_0)\,dX\right|
 \le C\|f\|_{U^s(\mathbb R^2)}
\]
with $s\ge2$ and $C$ depending only on $n,b,D$.
\end{lemma}
\begin{proof}
Put $\Lambda=H\cap\Gamma$, $K=\ker(\pi_0|_H)$. The image
$\pi_0(\Lambda)$ has finite index in $\Gamma_0$ by compactness.
Over $u\Gamma_0$ average equally over representatives
$v\pi_0(\Lambda)$ in $\Gamma_0$, and for each take the image of
Haar probability on $K/(K\cap\Lambda)$ by
$z\mapsto\widetilde u\,\widetilde v z\Lambda$, with tildes denoting
lifts to $H$. This is Haar disintegration, first over
$G_0/\pi_0(\Lambda)$ and then over the finite covering.
Indeed translations in $K$ and conjugations by $\Lambda$ preserve
the fiber probability, and integrating yields an $H$-invariant
probability. Local sections show that continuous input tests give
continuous conditional means.

Lift $p$ polynomially using a linear section on Lie algebras.
Since $\pi_j(K)=G_j$ for $j\ne0$, lift
$\pi_j(\widetilde p(X)\widetilde v)$ again to $p_j(X)\in K$.
Degrees are bounded in terms of $b,D$. It suffices to bound
\[
 \int_{K/(K\cap\Lambda)}\int_{\mathbb R^2}
       f(X)\prod_{j\ne0}\Psi_j(p_j(X)z)\,dX\,dz ,
 \qquad \Psi_j(z)=F_j(\pi_j(z)\Gamma_j).
\]

We use polynomial exhaustion \cite{PET,BL} with an ordering adapted
to the lower central series as in \cite{Austin,Leibman}. For related
estimates in terms of the Gowers norm of a weight, see
\cite[Lemma~3.5]{FHK} for commuting transformations and the discussion
following (4) in \cite{BPK} for nilpotent actions.

Normalize each map
by replacing $p_j$ by $p_j(0)^{-1}p_j$, absorbing left constants
in the tests. For each nonconstant map record the deepest
$K_{(l)}$ containing its range and the leading homogeneous part of
its image in $K_{(l)}/K_{(l+1)}$. Count the distinct leading parts
in each layer and degree, ordering first by increasing layer and
then by decreasing degree. All maps retain the degree bound $dl$
in weight $l$, with $d$ the initial degree bound.

When no constant maps remain, choose a pivot $p_*$ in the deepest
occupied layer of least degree there. Change variables
$z\mapsto p_*(X)^{-1}z$. In the pivot layer this subtracts one
common polynomial, decreasing the count at the pivot degree by one
and preserving all earlier counts. The pivot itself becomes constant.
Remove all constant maps by Cauchy--Schwarz in $z$ and all earlier
shifts, then expand the square using $X,X+h$. This replaces the
current target by its difference with increment $h$ and duplicates
the surviving maps at $X,X+h$. After normalization the two copies
have the same leading part. Thus the tuple decreases lexicographically
at every pivot. Initial constant maps require at most one preliminary
squaring. Decisions can be made with the shifts as indeterminates
since polynomial identities and leading parts specialize correctly
off null sets.

The number of steps is bounded in terms of $n,b,d$. Indeed the tuples
have fixed length, the number of maps at most doubles per step, and
the finitely branching tree of decreasing tuples has no infinite
branch. Continue squaring without maps to a common number $s\ge2$.
All shifts lie in $Q-Q$ on the support of the target products.
The initial absolute value to power $2^s$ is therefore bounded by
a fixed constant times the full $s$-cube integral of $f$.
\end{proof}

\subsection{Degree on a curved arc}
For an integer polynomial progression, algebraic complexity measures
the degrees that can occur in an exact identity
$\sum_j Q_j(x+a_j(t))=0$ \cite{Kuca} (see also \cite[Problem~34]{KucaSurvey}). Recent work of
Le \cite{Le,LePolar} treats scalar and polarized identities and
attributes a confluent Vandermonde argument to Gupta \cite{Gupta}.
Here we need bounds on the coefficients of polynomials in two variables
when the sum of their translates stays bounded on a shrinking arc.

Consider intervals of length $a\to0$ starting at $u$ near
$\operatorname{supp}\chi$, and normalize by
\[
 \gamma(u+at)=\gamma(u)+S Y(t),\qquad
 S(x,y)=(ax,ag'(u)x+a^2y).
\]
Thus $Y_1=t$, $Y_2(0)=Y_2'(0)=0$, and $Y_2''(t)=g''(u+at)$.
All bounds below concern sequences, with indices suppressed. We call
a family of polynomials bounded if it has bounded coefficients and
bounded degree. A function of $X,Y(t)$ that is bounded on $Q\times[0,1]$
and polynomial of fixed bounded degree in $X,Y$ has smoothly convergent
subsequences on bounded boxes by the compactness argument in Lemma~\ref{haar},
even if its ambient coefficients diverge.

\begin{lemma}\label{differential}
Let $m\ge1$, let $c_0,\ldots,c_m$ be distinct real numbers and put
$M=m(m+1)/2$. Suppose
\[
             \sum_{j=0}^m P_j(X+c_jY(t))+E(X,Y(t))
\]
stays bounded on $Q\times[0,1]$. The polynomials have a fixed
degree bound, with $\deg E\le d$ (take $d=-1$ if $E=0$). Then all
coefficients of each $P_j$ above degree $d+M$ are bounded.
\end{lemma}
\begin{proof}
Take any derivative of order $d+1$ in $X$ to remove $E$, writing
$Q_j$ for the differentiated polynomials. At $t=t_0$ take the Taylor
coefficients of orders $0,\ldots,m$ in the parameter. This gives
a system for $Q_j(X+c_jY(t_0))$ with matrix $A(\partial_X)$, where
\[
 A_{lj}(\xi)=[w^l]\exp\big(c_j\,\xi\cdot(Y(t_0+w)-Y(t_0))\big).
\]
Its right sides have bounded coefficients by the preceding compactness.
Row $l$ is a polynomial in $c_j$ with leading term
$c_j^l(\xi\cdot Y'(t_0))^l/l!$. Hence
\[
 \det A(\xi)=
 \frac{\prod_{i<j}(c_j-c_i)}{\prod_{l=0}^m l!}
                  (\xi\cdot Y'(t_0))^M .
\]
The prefactor is one for $c_j=j$. Apply the adjugate, whose
coefficients are bounded, and undo the bounded translations.
We obtain coefficient bounds for $(Y'(t_0)\cdot\nabla)^M Q_j$.
Take $M+1$ equally spaced $t_0$ in $[0,1]$. Since
$Y'(t_0)=(1,Y_2'(t_0))$ and $Y_2''(t)=g''(u+at)$ is bounded away
from zero, the slopes are uniformly separated. Vandermonde inversion
bounds all derivatives of order $M$ of $Q_j$ in coefficient norm,
as desired.
\end{proof}

\begin{lemma}\label{degree}
Let a connected rational subgroup $H\le\prod_jG_j$ project onto
every pair and satisfy
$H\cap G_j=\{1\}$ in every singleton embedding. Suppose polynomial
maps $q_j$ of fixed bounded degree satisfy
\[
 q(X,Y(t))=(q_j(X+jY(t)))_j=v(X,t)\alpha(X,t),\qquad \alpha(X,t)\in H,
\]
with $v$ bounded in the group on $Q\times[0,1]$. After multiplying
each $q_j$ on the left by the exponential of a bounded polynomial,
their degrees are bounded in terms of $n$ alone.
\end{lemma}
\begin{proof}
Every such $G_j$ has step at most $n-2$. In fact lift $n-1$
arbitrary elements in slot $j$ to $H$, making one different slot
trivial in each lift. Their iterated commutator is supported in
slot $j$ alone. Moreover the image of $H$ modulo the product $Z$
of the centers still has trivial singleton intersections. A lift of
a singleton there has central entries everywhere else, so its
commutator with $H$ is trivial. Surjectivity makes the remaining
entry central too.

Induct on the step, starting with the trivial group. Apply induction
modulo $Z$, lifting the bounded left corrections by linear sections.
They only change $v$ by a bounded left factor. In logarithmic coordinates
we may now write
\[
 \log q=U+W,\qquad W=(W_j(X+jY))_j\in\mathfrak z ,
\]
where $U$ is separated and has degree bounded in terms of $n$,
by choosing a linear section in each coordinate.

Choose a vector space complement $\mathfrak e$ of $\mathfrak h$
in $\mathfrak g$ compatible with the upper central series. Write
$\pi$ for projection onto it and define $R$ by
$\exp L=\exp R(L)\exp B(L)$ with $R(L)\in\mathfrak e$ and
$B(L)\in\mathfrak h$. These are polynomial maps of degree bounded
in terms of the step alone. Indeed split $L$ first modulo the
penultimate term of the upper central series, then successively
solve for each remaining layer by linear projection after subtracting
the known bracket terms. Bracketing with the algebra carries each
term of this series into the previous one. Thus $R$ depends only on
the coset $\exp(L)H$, and for central $W$,
$R(U+W)=R(U)+\pi W$.

On the arc this last expression equals $R(\log v)$ and is bounded.
Apply Lemma~\ref{differential} with slopes $0,\ldots,n-1$ and error $R(U)$ to see that all
sufficiently high coefficients of each $\pi W_j$ are bounded,
with threshold depending only on $n$. The restriction of $\pi$
to each singleton is injective. Hence we can remove the high
terms of each $W_j$ by bounded central left corrections, completing
the induction. Products of the corrections have bounded logarithms
in coefficient norm by the group law.
\end{proof}

\subsection{Proof of (I)}
By approximation it suffices to treat generators of $V_r$ with tests
bounded by one. Fix the slot $k$ to be estimated. For a small fixed $c>0$
put $a=cr$. In the progression average replace the arc parameter
by $u+at$, averaging $t$ uniformly over $[0,1]$ and $u$ against
$\chi(u)\,du$. The cost is $o(1)$ by translation continuity.
Write the starting point as $z+SX$, averaging $z$ over $\mathbb T$
and $X$ over $Q$. For each $u$ discard $z$ for which any argument
crosses a grid boundary as $X,t$ vary. These points have measure
$O(c)$ since the ranges have diameter $O(cr)$.

On a retained box the factors have the form
$F_j(p_j(X+jY(t))\Gamma_j)$, by absorbing constant translates and
$S$ into the polynomials. We claim that the absolute value of this
normalized box average is at most
\begin{equation}\label{chart}
 C_n\int_0^1\int_{Q} U(z+SX+k\gamma(u+at))\,dX\,dt+o(1),
\end{equation}
where $U$ is constant on each square of side $r^3$, equal to the
$U^s$ norm of the target rescaled to $Q$ there. The error is uniform
for fixed complexity and $c$. We may pass from any sequence of boxes
to a subsequence and fix the nilmanifolds.

First normalize each $p_j$ to take value $1$ at zero by right
lattice multiplication and a bounded constant on the left. If a
nonzero horizontal character $\xi$ has bounded coefficients on this
map, remove the bounded left factor
$\exp(\xi(p_j)V)$ with $d\xi(V)=1$ and continue in its rational
kernel. By dimension descent and taking subsequences for the
countable character lattices, we obtain maps $q_j$ in groups again
denoted by $G_j$, normalized at zero, with every nonzero horizontal
character diverging in coefficient norm. All removed factors have
smoothly convergent subsequences.

Now perform the same descent on the joint map $q$ of
Lemma~\ref{degree}, testing boundedness on the restricted box
$Q\times[0,1]$. At every step the current map equals $1$ at the
origin, so bounded oscillation suffices. The removed factors converge
smoothly along subsequences by the compactness in Lemma~\ref{haar}.
We arrive at $q=v\alpha$ with $v$ converging smoothly and
$\alpha$ taking values in a connected rational subgroup $H$.
By Lemma~\ref{haar} the joint law of $(X,t,\alpha(H\cap\Gamma))$
converges to the product of uniform measure on the box and Haar
probability on $H/(H\cap\Gamma)$. All log coordinates used in the descent remain
polynomials of fixed bounded degree in $X,Y(t)$.

The group $H$ projects onto each pair. Otherwise its projected
rational subgroup is killed by a nonzero horizontal character of that
pair, since a subalgebra surjecting onto the abelianization generates
the whole nilpotent algebra by successive brackets. We would obtain
a bounded sum
$P(X+iY(t))+P'(X+jY(t))$ of two individual characters on the maps.
Apply Lemma~\ref{differential} with the two slopes $i,j$ and
$d=-1$. Since $M=1$, all nonconstant coefficients are bounded.
The constant terms vanish by normalization, a contradiction.

Let $N_j=H\cap G_j$, normal in $G_j$ by surjectivity, and divide
by $N=\prod_jN_j\subset H$, denoting quotients by bars. The
quotient joining has trivial singleton intersections. Apply
Lemma~\ref{degree} to $\bar q$, lifting the bounded corrections
to the individual groups. Incorporate them into $v$ and absorb their
inverses in the tests. Thus the maps $\bar q_j$ now have degree
bounded in terms of $n$ and $\alpha$ is unchanged.

With the removed factors included, our integrand is
$\prod_j A_j(X,t,\pi_j(\alpha)\Gamma_j)$ with tests converging uniformly
along a subsequence. Under Haar probability on the joining the fibers
over $\bar H$ have product measure, since $N$ and its lattice are
products. Indeed the projected joining lattice is the intersection
of $\bar H$ with the product lattice because $N\subset H$.
Averaging all nontarget tests on their individual fibers and taking
the conditional mean on $\bar H$ given slot $k$ as in
Lemma~\ref{conditional} gives a function $B_{X,t}$ of that quotient
coordinate. Local sections and compactness give equicontinuity in
all variables. Since $\bar\pi_k(\bar\alpha)=\bar v_k^{-1}
\bar q_k(X+kY(t))$, replacing the product of the other tests by
\[
 B_{X,t}\big(\bar v_k(X,t)^{-1}
           \bar q_k(X+kY(t))\bar\Gamma_k\big)
\]
costs $o(1)$ while leaving the target unchanged. Indeed
the two Haar integrals agree even with the unreduced target by
product disintegration, and joint equidistribution applies to
both tests, by uniform convergence.

For fixed $t$ partition the target parallelogram
$z+S Q+k\gamma(u+at)$ into grid squares of side $r^3$ contained
in it, losing relative area $O(r^3\|S^{-1}\|)=o(1)$. On each square
freeze $X$ in $B_{X,t}$ and $\bar v_k$ only, at cost $o(1)$ by the
same diameter estimate and uniform continuity of the action of
compact sets of translations. The remaining argument of $B$ is a
constant left translate of $\bar q_k$ composed with an affine map.
Its degree is bounded in terms of $n$ alone. Rescale the square to
$Q$ and apply Lemma~\ref{conditional} to obtain \eqref{chart},
with a common $s=s(n)$. This subsequence argument proves uniformity,
since any fixed positive violation would persist on every subsequence.

Average \eqref{chart} over $z,u$. Translation invariance and
H\"older give $|T(\mathbf b)|\le C_n d_{r^3}^s(b_k)+O(c)$ in the
limit. Let $c\downarrow0$ to prove (I).

\section{Enlarging the squares}\label{change}
We prove \eqref{move}. Write $h=r^{3/4}$, $R\le h<2R$.
By telescoping and nesting it suffices to show
\begin{equation}\label{goal}
 \int_I\int_{\mathbb T} f(x)
   \prod_{j=1}^{n-1}b_j(x+d_j\gamma(t))\,dx\,\chi(t)\,dt=0
\end{equation}
in the limit, where $f\perp V_R$, $b_j\in V_r$, and the $d_j$ are
distinct nonzero integers. We have translated the target to $x$ and
renumbered the other slots. By approximation take the $b_j$ to be
generators with tests bounded by one, and assume $|f|\le1$.

On writing $t=u+hw$, $0\le w\le1$, we can use the tangent line
to locate each $r$-square since $h^2=o(r)$. We cannot use the same
approximation in an orbit of unbounded coefficients. We first give
the estimate needed for the tangent lines, then show how to
evaluate the rapidly varying factors at a new independent parameter.

\subsection{Tangent lines}
We will control an average of directional uniformity norms by a
higher-order uniformity norm on squares. For related concatenation
estimates for box norms see \cite{KKL,TZ}.

\begin{lemma}\label{tangent}
Let $v=\gamma'(u)$. Suppose $|W_j|\le1$ and for each $Z$ the
function $w\mapsto W_j(Z,w)$ is a nilsequence of uniformly bounded
complexity. Allow arbitrary measurable dependence on $Z,u$ and
auxiliary parameters, with joint measurability. If $|f|\le1$ and
$f\perp V_R$, then
\[
 \int_I\left|\int_0^1\int_{\mathbb T}
 f(x)\prod_{j=1}^{n-1} W_j(x+d_j hwv,w)\,dx\,dw\right|du=o(1).
\]
\end{lemma}
\begin{proof}
Put $C=1+\max_j|d_j|$ and let $\kappa$ be the law of the difference
of two independent uniform points of $[-C,C]$. Define
\[
 D_k(v)=\int_{\mathbb R^k}\int_{\mathbb T}
     \Delta_{a_1hv,\ldots,a_khv}f(x)\,dx\,
     d\kappa(a_1)\cdots d\kappa(a_k).
\]
This is nonnegative by averaging the last difference. We first show
that a lower bound $\delta>0$ on the inner absolute value implies
$D_k(v)\ge c(\delta)>0$ for some fixed $k$.

Remove the slopes one at a time. At slope $d$ translate the spatial
variable to make $x+dhwv$ stationary. For fixed spatial variable
and earlier shifts the factors of this slope are a product of
translates of nilsequences in $w$. Apply Lemma~\ref{inverse}(1)
to that product, with all remaining factors and interval cutoffs
as the function being tested. A lower bound on the integral gives,
by taking $\epsilon$ small and applying H\"older, a lower bound
on the integral of the $2^q$-th power of the resulting $U^q$
norm in $w$. Expanding duplicates the remaining factors at
$w+\omega\cdot a$, with conjugations and $q$ new increments in
$[-1,1]$ by the interval cutoff. The target acquires the increments
$-d a_i hv$. Previous increments are unchanged, and after undoing
the spatial translation all surviving factors have their original
slopes with fixed translates in both arguments. All complexity
bounds remain fixed at each of the $n-1$ steps.

After the last step integrate in $x$ first and bound the remaining
cutoff integral by one. For a fixed $l$ and coefficients $\alpha_i$
each equal to some $-d_j$ we obtain
\[
 \int_{[-1,1]^l}\left|\int_{\mathbb T}
       \Delta_{\alpha_1a_1hv,\ldots,\alpha_la_lhv}f(x)\,dx\right|da
       \ge c_0>0 .
\]
Square by Cauchy--Schwarz. For each inner integrand $G$,
$|\int_{\mathbb T} G|^2\le
\int_{\mathbb R}\int_{\mathbb T}\Delta_{ahv}G(x)\,dx\,d\kappa(a)$
by averaging translates before squaring. This expression is
nonnegative, so dominate the law of each $\alpha_i a_i$ by a fixed
multiple of $\kappa$. This proves the claim with $k=l+1$.

It remains to show $\int_I D_k(\gamma'(u))\,du=o(1)$ for fixed $k$.
Discard $|a_1|<\epsilon$ at cost $O(\epsilon)$ and change variables
\[
 Y=(h/R)a_1\gamma'(u),\qquad \rho_i=a_i/a_1,\quad \rho_1=1.
\]
The Jacobian for $(a_1,u)\mapsto Y$ has absolute value
$(h/R)^2|a_1 g''(u)|$ and the map is injective. The resulting density
in $(Y,\rho_2,\ldots,\rho_k)$ is bounded on a fixed box for fixed
$\epsilon$. The slopes $\omega\cdot\rho$, $0\ne\omega\in\{0,1\}^k$,
are distinct and nonzero off finitely many proper hyperplanes.
Discard small neighborhoods of them. Split the base point over
the $R$-squares and rescale each to $Q$. For fixed ratios this is
exactly \eqref{linear}, with the density as $W$, the rescaled target
at the origin and translated copies cut off on a fixed larger box
at the other vertices. Its average is bounded by a fixed multiple
of $d_R^{2^k}(f)$ by H\"older. This vanishes by Lemma~\ref{spaces}.
Shrink the neighborhoods and let $\epsilon\downarrow0$.
\end{proof}

\subsection{Simultaneous rounding}
A finite residue calculation will allow us to split the orbits
without mixing the arbitrary cell labels of different inputs.

\begin{lemma}\label{round}
Given a finite list of rational rows $L$ on $\mathbb R^q$, a
vector $A$ and $M>0$, one can choose $K\in M\mathbb Z^q$ with
\[
 |A-K|\le C M,\qquad LK=0\quad\text{whenever } |LA|\le M .
\]
More precisely, round the coordinates of $A/M$ independently with
the law $\theta$ of Section~\ref{pre}, obtaining an integer vector
$m$. Then $K=M(m-z)$ where $z$ is a bounded integer vector depending
only on $m\bmod P$, for a fixed integer $P$. The constants depend
only on the rows.
\end{lemma}
\begin{proof}
Clear denominators. For each resulting integral row $T$ the smallness
condition implies $|Tm|\le B$ for a fixed integer $B$. Consider all
systems consisting of a subset of the rows and right sides in
$\{-B,\ldots,B\}$. Every system without an integral solution is
insoluble modulo some integer by Smith normal form. Take $P>2B$
a common multiple of these finitely many moduli. For the given residue
vector impose $Tz=t$ whenever $Tm\equiv t\bmod P$ with $|t|\le B$.
The system is soluble modulo $P$, hence over the integers. Take one
solution in advance for each residue vector.
\end{proof}

Here is a group version. In fixed rational coordinates on a product
$G$ choose $N$ with $\exp(N\mathbb Z^{\dim G})\subset\Gamma$,
by clearing denominators in the ordered coordinates. Given a finite
list of connected rational subgroups $J$ and $d\in\mathfrak g$,
one can choose $\zeta\in\Gamma$ with
\begin{equation}\label{compact}
 \exp d\,\zeta^{-1}\text{ in a fixed compact set},\qquad
 \zeta\in J\quad\text{whenever }d\in\mathfrak j .
\end{equation}
Apply Lemma~\ref{round} to $d$ at scale $N$ with all defining rows
of the subalgebras, multiply $\exp d$ on the right by $\exp(-K)$,
and take logs. The first layer of the lower central series is bounded.
Repeat, including its coordinate rows and taking a fixed multiple
of $N$ larger than that bound. The new $K$ vanishes there, so the
second layer becomes bounded without changing the first. Continue
through all layers. Membership is preserved throughout. The compact
set depends only on the group and the subgroup list. All intermediate
values in log coordinates are polynomially bounded in $1+|d|$.
Once the finitely many residues are specified, each slot uses only
its own data, polynomial operations, and successive roundings.
This explains the simultaneity in Lemma~\ref{round}. Choosing
a reduction separately for each subgroup could require knowledge
of the cell labels of the other inputs.

\subsection{Changing the parameter in the orbits}
Fix $\epsilon>0$ and a model $G_j/\Gamma_j$ for each nontarget slot.
Use rational bases adapted to the lower central series of the factors
as product coordinates on $G=\prod_j G_j$, and put $\Gamma=\prod_j\Gamma_j$.
Work on a bounded lift with periodic copies of the cells.
For each $(x,t)$ take the formulas $F_j(p_j(\cdot)\Gamma_j)$ from the
cells of $x+d_j\gamma(t)$. Put $F=\prod_j F_j$ and
\[
 p(s)=(p_j(x+d_j\gamma(s)))_j,\qquad s\in I,
\]
keeping $x$ and the formulas fixed even when a point leaves its cell.

We will use random integers drawn at $(x,t)$ to factor
\begin{equation}\label{split}
 p(s)=e(s)a(s)\sigma,\qquad \sigma\in\Gamma,\qquad s\in I.
\end{equation}
Compare the factorization of polynomial sequences in
\cite[Theorem~1.19]{GT}. Here the same integers must work for
every $s$, and after fixing residues we must be able to make the
choices separately in each slot. The log coefficients of $e$
are bounded by a fixed power of $1/r$, while those of $a$ may be
arbitrary. We claim that in \eqref{goal} we may replace
\begin{equation}\label{fresh}
 F(p(t)\Gamma)\quad\text{by}\quad
 \mathbb E\int_I F(e(t)a(t_*)\Gamma)\,\frac{dt_*}{|I|}
\end{equation}
with limiting error at most $4\epsilon$. We average over the integers
and a single independent $t_*$ common to all slots. On a short interval
next to $t$ we can freeze $e(s)$ at $e(t)$ and compare the short
and full averages of the same orbit.

For two large circle frequencies $\alpha$ and $-\alpha+\delta$ with
small sum, we want the large parts to cancel exactly, leaving $\delta$
at the original parameter. Lemma~\ref{round} achieves this for all
small linear combinations on a fixed list.

\smallskip
\noindent\emph{One round.}
Fix $s_0\in I$. Choose a basis starting with $1$ for the restrictions
of polynomials in $\gamma(s)$ up to the maximum degree needed, adapted
to increasing degree, with all other elements zero at $s_0$. In
weight $k$ use degrees at most $Dk$, where $D\ge1$ bounds the initial
degrees. This suffices by the bracket rule. Expansion in this common
basis uses fixed linear maps. Write $|\cdot|_+$ for the largest
absolute value of a nonconstant coefficient.

Start with $a=p$, $e=\sigma=1$. Suppose $a(s)$ lies in a connected
rational subgroup $J$ for every $s$. We give a single rule for a
finite list of possible $J$, each with a finite list of nonzero
horizontal characters. Extend each differential $d\xi$ to a rational
linear form $L_\xi$ on $\mathfrak g$. Apply Lemma~\ref{round} at a scale $M$
divisible by $N$ to the coefficient array of $U(s)=\log a(s)$.
Use the defining rows of all listed subalgebras on each coefficient
vector and the rows $L_\xi$ on each nonconstant one. Restrict
the rows to the coordinates allowed by the degree bound, keeping
the other entries zero. Denote the rounded function by $K$ and put
\[
 D_0=U-K,\qquad B=K(s_0),\qquad
 \widetilde a=\exp(-D_0)a\exp(-B).
\]
By linear independence every coefficient of $U$ lies in $\mathfrak j$,
so the rounding preserves membership in $\mathfrak j$. Thus
$K,D_0$ take values there and the coefficients of $D_0$ are $O(M)$.
The constant coefficient $B$ lies in $M\mathbb Z^{\dim G}$, so
$\exp B\in J\cap\Gamma$.

Apply \eqref{compact} to $D_0(t)$ with the subgroup list of this
round. Update the three factors by
\begin{equation}\label{update}
 e\ \longleftarrow\ e\exp D_0\,\zeta^{-1},\qquad
 a\ \longleftarrow\ \zeta\widetilde a\zeta^{-1},\qquad
 \sigma\ \longleftarrow\ \zeta\exp B\,\sigma .
\end{equation}
This preserves \eqref{split}. The correction $\exp D_0(t)\,\zeta^{-1}$
lies in a fixed compact set in $G$. Since $\zeta\in J$, for every
horizontal character of $J$ we have
\[
 \xi(a_{\rm new})=d\xi(K-B)=\xi(a_{\rm old})-d\xi(D_0)-d\xi(B).
\]
Hence every listed character of $J$ with $|\xi(a_{\rm old})|_+\le M$
vanishes on $a_{\rm new}$. For each listed character of $J$ the
nonconstant coefficients change by $O(M)$, regardless of the size of $B$.

\smallskip
\noindent\emph{The lists.}
Use $m=\dim G$ rounds and a tree rooted at $G$.
The case $m=0$ is immediate. At a node $J$ of depth $i-1$
choose the finite character test following Lemma~\ref{haar} to
accuracy $\epsilon$ on $J/(J\cap\Gamma)$, both for $I$ and for
shrinking subintervals. Allow log coordinates in the fixed analytic
span above and the tests $y\mapsto F(Cy\Gamma)$, where $C$ ranges
over products of the first $i-1$ compact sets in \eqref{compact}. These tests
form a precompact family. The children are the common real kernels
of nonempty subsets of the characters. They are connected, rational,
and of smaller dimension.

Round $i$ uses all nodes through depth $i-1$, including earlier ones.
The compact bound in \eqref{compact} uses only the subgroup list.
Thus the first $i-1$ bounds require only nodes through depth $i-2$,
and we can choose the tests in order of increasing depth. Perform
all rounds on every tuple, using fresh randomness at each draw.
We choose a branch only in the proof of \eqref{fresh}.

\smallskip
\noindent\emph{The scales.}
At the start of round $i$, take the joint law of $(x,t)$ with
measure $dx\,\chi(t)\,dt$ and all earlier integer choices. For
$A\ge1$ let $S_i(A)$ be the sum over this round's rows $L_\xi$
of the limiting probabilities that $|L_\xi(U)|_+\le r^{-A}$.
The extensions allow us to test $a$ even outside the domain of $\xi$. Since $S_i$ is bounded and
nondecreasing, choose $A_i\ge1$ larger than the preceding exponents
with $\sup_A S_i(A)-S_i(A_i)<\epsilon/m$. Use
$M_i=N\lceil r^{-A_i}/N\rceil$. For any fixed $B_*>A_i$ the limiting
probability that some test lies in $(M_i,r^{-B_*}]$ is at most
$S_i(B_*)-S_i(A_i)<\epsilon/m$. Thus $B_*$ can be chosen after
all rounds.

For any fixed $B_*>A_m+1$, outside an event of limiting probability
at most $\epsilon$, every test in every round $i$ is either small
(at most $M_i$) or larger than $r^{-B_*}$. Begin at $G$. In each
round descend to the common kernel of the small characters of the
current node, stopping at the first round $i$ with none small.
If we descend $m$ times, the final $a$ is trivial. Otherwise let
$J$ be the stopping group. From round $i$ onward, $J$ remains on
every list, so $a$ stays in $J$ and every left correction from
these rounds lies in $J$. By \eqref{update}, each character chosen
at this node satisfies
\[
 |\xi(a_{\rm final})|_+\ge r^{-B_*}-O(mM_m)\ge \tfrac12 r^{-B_*}
 \qquad\text{for small }r.
\]

\smallskip
\noindent\emph{Dependence on the parameter.}
With $x$ and the cell labels fixed, the coefficient arrays depend
only on earlier integers. The only evaluations at $t$ in the construction
are those of $D_0(t)$ in \eqref{compact} and in the left corrections.
For some fixed $A\ge1$ independent of $B_*$ we have
$d_G(e(s),e(t))\le r^{-A}|s-t|$ for every realization at $(x,t)$
and all $s\in I$.

Indeed, treating the analytic basis values as independent variables
in a fixed bounded box, the rounding arguments in \eqref{compact}
and the product of left corrections have derivatives bounded by
$r^{-A}$ with preceding integers fixed. The coefficients of $D_0$
are $O(M_i)$, and the integers in \eqref{compact} are polynomially
bounded in $1+M_i$. All group operations, including right translation
of tangent vectors to the identity, are polynomial in log coordinates.
The coefficient roundings may involve arbitrarily large integers,
but only the errors $D_0$ enter these evaluations.

\smallskip
\noindent\emph{Verification of \eqref{fresh}.}
Put $\ell=r^{A+3}$ and $I_t=[t,t+\ell]$, contained in $I$ for
$t\in\operatorname{supp}\chi$ and small $r$. In \eqref{goal} replace
$F(p(t)\Gamma)$ by the average of $F(p(s)\Gamma)$ over $s\in I_t$,
still using the labels at $(x,t)$. This costs $O(\ell+\ell/r)$
after integration. Indeed, shifting $t$ by $v\in[0,\ell]$ in the
original product costs at most $v\|\chi'\|_1$ by translation of the
density. Restoring the labels at $t$ costs $O(v/r)$ since the
affected $x$ lie in translates of strips of width $O(v)$ along
the grid lines.

Draw the integers at $(x,t)$ only. For each outcome and $s\in I_t$,
right invariance gives
\[
 |F(p(s)\Gamma)-F(e(t)a(s)\Gamma)|
 \le \operatorname{Lip}(F)\,d_G(e(s),e(t))=O(\ell r^{-A}).
\]
It remains to compare the averages of $F(e(t)a(s)\Gamma)$ on
$I_t$ and $I$. If $a$ is trivial, they agree. Otherwise, outside
the exceptional event, write $e(t)=CE$, with $C$ the product of
the corrections strictly before the stop and $E\in J$ the product
of the rest. Use the test $y\mapsto F(Cy\Gamma)$ on the single
orbit $s\mapsto Ea(s)$ in $J$. For every tested character,
\[
 \operatorname{osc}_{I_t}\xi(Ea)
 =\operatorname{osc}_{I_t}\xi(a)
 \ge c\ell^{J_0}r^{-B_*}/2
\]
by the analytic estimate following Lemma~\ref{haar}, for a fixed
$J_0$. Take $B_*>\max\{A_m+1,(A+3)J_0\}$. The oscillations then
diverge uniformly on both intervals. Since $E$ enters only through
the orbit, the test belongs to the family chosen at the stopping node.
Both averages are within $\epsilon$ of the same Haar integral.
Their difference is at most two on the exceptional event, whose
limiting probability is at most $\epsilon$. Integrating proves
\eqref{fresh} with limiting error at most $2\epsilon+2\epsilon$,
using the full law of the integers at $(x,t)$.

\subsection{Return to the tangent lines}
In the modified integral write $t=u+hw$, averaging $w$ uniformly
on $[0,1]$ and $u$ against $\chi(u)\,du$, at cost $o(1)$.
Choose the original cell in each slot using
\[
            Z_j=x+d_j\gamma(u)+d_j hw\gamma'(u).
\]
This changes the integrand only on a set of measure $O(h^2/r)=o(1)$.
At a boundary of the fundamental square we may use the lift of $Z_j$
in the translate by $d_j\gamma(u)$ of that square, losing a strip of
measure $O(h)$ in $x$.

All remaining continuous uses of $u+hw$ are evaluations in the fixed
analytic basis in the left corrections and in \eqref{compact}.
Replace just those evaluations by Taylor polynomials at $u$ of
a sufficiently large fixed degree $D'$. Keep the coefficient arrays
in the basis and all evaluations at $t_*$ exact. This costs $o(1)$. Indeed their
errors are $O(h^{D'+1})$, and with the preceding integers unchanged
the relevant evaluation maps have derivatives bounded by a fixed
power of $1/r$ by the same polynomial bounds as above. Couple the
roundings up to the first disagreement. For matching choices the
right factor $a(t_*)$ is unchanged and cancels in the metric.
In particular the unbounded coefficients in the original orbit have
never been applied to an approximate argument.

Fix $u,t_*$. Expand the expectation over the finitely many residue
patterns of all applications of Lemma~\ref{round}. Write $\mathbf m_j$ for all rounded integers in slot $j$
and take a common multiple $P$ of the finitely many moduli.
For a pattern $\rho=(\rho_j)_j$, use the table entries prescribed
by $\rho$ throughout, drawing integers by the original rounding
laws. Denote by $H_j^\rho$ the resulting value of the test in
slot $j$. The expected product is exactly
\[
 \sum_\rho\prod_{j=1}^{n-1}
 \mathbb E_j^\rho\big[1_{\{\mathbf m_j\bmod P=\rho_j\}}H_j^\rho\big].
\]
Indeed each history is counted with its original probability in
exactly one summand. With table entries prescribed the draws in the
different slots are independent. In particular these expectations
include the probabilities of the indicated events.

For fixed $Z_j$, the cell formula in slot $j$ is fixed and $x$ is
affine in $w$.
In this formula the coefficients of the initial function of $s$,
namely $\log p_j(x+d_j\gamma(s))$, are polynomial in $x$. Every
subsequent operation is polynomial in $w$ and the earlier integers,
or is the rounding of such a polynomial. This includes the final
evaluation at the independent $t_*$. The number of operations and
degrees are fixed. Lemma~\ref{interpolate} therefore expresses the
expected test of this slot, including the residue indicators, as
a polynomial nilsequence in $w$ of uniformly bounded complexity.

Absorbing $d_j\gamma(u)$ into the spatial variable of each test
gives precisely Lemma~\ref{tangent}. Every term tends to zero,
uniformly in the auxiliary parameter $t_*$. Thus \eqref{goal}
has magnitude $O(\epsilon)$ in the limit. Letting $\epsilon\downarrow0$
proves (II) and completes the proof.\qed

\section*{AI disclosure}
The manuscript was generated gradually in the following four chats with OpenAI's models:
\begin{itemize}
\item \href{https://chatgpt.com/share/6aca569a-f04c-83eb-833c-81ab5822a32f}{ChatGPT-5.6 Sol, August 28 -- September 3, 2026}, 
\item \href{https://chatgpt.com/share/6aa15da8-6750-83ed-82e0-2f5418e7df7c}{ChatGPT-6 Astra, September 5--9, 2026},
\item \href{https://chatgpt.com/share/6aa15df7-db54-83ed-8f32-d0f944296ac0}{ChatGPT-6 Astra, September 9, 2026},
\item \href{https://chatgpt.com/share/6b2bd3ac-4d00-83eb-af7f-919ec6928595}{ChatGPT-6.3 Astra, December 20--21, 2026}.
\end{itemize}
The chats were mutually dependent via ChatGPT's internal library. They were initially directed towards the papers \cite{DurcikKovac2020} and \cite{NCT}, and then guided by generic prompts.
My intention is to digest and address the proof in a cooperative, non-competitive, time-insensitive environment.

\end{document}